\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Growth Laws and Critical Cores}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Growth Laws and the Existence of Critical Cores in Algebraic Generation},
  pdfsubject={Generation length in joins and intersections of multilinear identity classes},
  pdfkeywords={Generation length, multilinear identities, finite joins, almost nilpotent varieties, regular variation}}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\setlist{itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]
\newcommand{\V}{\mathcal V}
\newcommand{\W}{\mathcal W}
\newcommand{\U}{\mathcal U}
\newcommand{\D}{\mathcal D}
\newcommand{\A}{\mathcal A}
\newcommand{\C}{\mathcal C}
\newcommand{\Tt}{\mathcal T}
\newcommand{\R}{\mathcal R}
\newcommand{\Fq}{\mathbb F_q}
\newcommand{\Id}{\operatorname{Id}}
\newcommand{\LL}{\Lambda}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\mbox{\nolinkurl{#1}}}}
\begin{document}
\title{\textbf{Growth Laws and the Existence of Critical Cores\\[4pt]
in Algebraic Generation}}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
For an algebra generated by a subspace \(S\), the length relative to
\(S\) is the least \(d\) such that words with at most \(d\) inputs span
the algebra. Let \(M_{\V}(B)\) be the largest such length in finite-dimensional
members of a multilinear identity class \(\V\) when \(S\) has
codimension at most \(B\). We allow any field and a finite signature
of arities from two to \(r\). For a join of \(s\) classes the maximum
lies between the largest constituent maximum and
\((r+1)^{\lceil\log_2 s\rceil}\) times that value, even after intersecting
the join and each constituent with a fixed class. The proof replaces
a subtree by one generator in a graded split extension. Every class
of positive exponential rate contains a minimal subclass of that rate.
Unbounded length also admits minimal subclasses. Both kinds of minimal
classes are prime for finite joins. For every nondecreasing regularly
varying \(g\) with \(g(B)/B\to\infty\), we construct a two-product
class with \(M(B)\sim g(B)\). Each of its subclasses with \(M\asymp g\)
has a proper subclass preserving all sufficiently large maxima under
either the codimension or the total dimension bound. The thresholds
may depend on the subclass.
\end{abstract}


\section{Introduction}
Two classes of algebras may admit short generating words for different
reasons. Retaining only the identities common to both classes can admit
algebras belonging to neither of them. How much longer can generation
take in the enlarged class? Conversely, how far can one shrink a class
by adding identities while preserving its growth?

For a finite-dimensional algebra \(A\) with generating subspace \(S\),
the length \(L(A,S)\) is the least \(d\) for which the bracketed words
with at most \(d\) inputs from \(S\) span \(A\). For example, the word
\((xy)(xy)\) has four inputs. In the algebra with basis
\(e_0,\ldots,e_B\) and only the products \(e_i e_i=e_{i+1}\)
for \(0\le i<B\), generation from \(e_0\) has length \(2^B\).
With one associative product the upper bound at the same codimension
is \(B+1\), because the span must increase at every length until it is full.

Fix a field \(K\) and a finite signature \(\Omega\) of multilinear
operations of arities in \(\{2,\ldots,r\}\), \(r\ge2\). An algebra is a
\(K\)-vector space with these operations. An identity is an equation
\(f(x_1,\ldots,x_d)=0\), where \(d\ge2\) and \(f\) is a linear combination
of words using each of the \(d\) variables exactly once in each term.
An \emph{identity class} consists of all algebras satisfying a given,
possibly infinite, list of these identities. The class may include
infinite-dimensional algebras. Only finite-dimensional pairs enter
the length maxima.

All subclasses considered below are identity classes over the same
field and signature. Their meet is intersection. Their join is the
class defined by all common multilinear identities, hence the smallest
identity class containing every constituent. No unit or constant is
supplied for free. A generating subspace need not have the least
possible dimension among generating subspaces.

\subsection{Results}
For nonnegative integers \(B\), define
\[
 M_{\V}(B)=\max\{L(A,S): A\in\V,\ 0<\dim A<\infty,\
                         S\text{ generates }A,\ \dim A-\dim S\le B\}.
\]
We call \(\dim A-\dim S\) the \emph{excess}. Write \(F_{\V}=\log_2 M_{\V}\).
The logarithmic rate \(\sigma(\V)\) is the limit of \(F_{\V}(B)/B\).
Section~\ref{sec:basic} proves that the maximum and the limit exist.

Let \(\V_1,\ldots,\V_s\) be a nonempty finite family and let \(\W\)
be another identity class, imposing a common restriction. With
\(\U=\W\cap(\bigvee_i\V_i)\) and \(\D_i=\W\cap\V_i\), we prove
\begin{equation}\label{eq:main}
 \max_i M_{\D_i}(B)\le M_{\U}(B)
 \le (r+1)^{\lceil\log_2 s\rceil}\max_i M_{\D_i}(B).
\end{equation}
The constant is uniform in the field, the identities and the budget.
It also works under a total dimension bound. A version with prescribed
generating dimension allows at most \(\lceil\log_2s\rceil\) additional
generators (Theorem~\ref{thm:join}). Example~\ref{ex:strict} shows why a
factor can be necessary. In particular,
\[
 \sigma\Bigl(\W\cap\bigvee_i\V_i\Bigr)=\max_i\sigma(\W\cap\V_i).
\]
More precisely, if \(\mathcal J=\bigvee_i(\W\cap\V_i)\), then
\(\mathcal J\subseteq\U\) and \(M_{\U}(B)/M_{\mathcal J}(B)\)
lies in \([1,(r+1)^{\lceil\log_2s\rceil}]\).
For a nonempty downward directed family the rate of its intersection
is the infimum of the rates. Increasing countable joins can behave
quite differently, even if every constituent has bounded length.

A \emph{core} for a property is an inclusion-minimal subclass with
that property. The following distinctions are central.
\begin{itemize}
\item Every class of positive rate has a core for its own rate.
Every unbounded class has a core for unboundedness. Each such core contained in a finite join is contained in a
single constituent (Theorem~\ref{thm:core}).
\item Requiring equality of every value \(M(B)\) also admits minimal
subclasses. Requiring only eventual equality can destroy existence.
\item For example, a class can have \(M(B)\sim B^2\) while each of
its subclasses of quadratic order has a proper subclass with exactly
the same maxima for all large \(B\). Theorem~\ref{thm:regular} gives
the full regularly varying range above linear growth.
Proposition~\ref{prop:positive} gives the analogous separation at
a positive rate.
\end{itemize}
The last two assertions coexist because the point at which two functions
begin to agree can tend to infinity during successive reductions.

\subsection{Related work}
Guterman and Kudryavtsev developed characteristic sequences and
dimension bounds for the length of nonassociative algebras
\cite{GK20,GK22}. Guterman, Kudryavtsev and Markova~\cite{GKM}
study the length of a direct sum of given algebras. A join here
ranges over all models of the common identities, including quotients
of subalgebras of such sums. We use the positive-input convention, including for
algebras that happen to possess a unit. The split null extension is
classical \cite{Schafer}. The step in Section~\ref{sec:join} is to
use complementary identities to put a shifted extension in a chosen
constituent while retaining the common restriction and the dimension bound.

There is an important precedent for minimality at the boundedness
threshold. Mishchenko and Valenti~\cite[Theorem~1]{MV} prove the
existence of almost nilpotent subvarieties for a single product in characteristic zero.
For a single binary product our unboundedness condition is equivalent
to the absence of a uniform nilpotency bound (Lemma~\ref{lem:truncate}). In positive
characteristic we restrict the lattice throughout to classes defined by
multilinear identities. We make no reduction from arbitrary identities.

There is a related argument for symmetric operads. Li et al.~\cite[Lemma~5.7(6)]{LiQi}
obtain a prime quotient of the same Gelfand--Kirillov dimension for
a finitely generated operad of Gelfand--Kirillov dimension one.
Their proof uses a finite interval of arities and Zorn's lemma.
Our finite interval in \eqref{eq:window} detects unbounded length,
and the quantitative comparison \eqref{eq:main} gives primeness
in the lattice of identity classes. Here primeness means containment
in a single constituent of a finite join. It does not refer to the
composition of operadic ideals.

Minimal varieties for exponential and polynomial \emph{codimension}
growth have been studied in \cite{GZ,GLZ}. Codimensions measure the
space of multilinear polynomials of a given degree modulo identities.
Here the independent variable is a dimension bound, and we maximize
the leaf count needed to span a finite model. For instance, the
commutative associative class has multilinear codimension one in every
positive degree and \(M(B)=B+1\). The distinction matters for the
minimality questions below.

\Needspace{9\baselineskip}
\section{Finite models and the rate}\label{sec:basic}

For a generated pair \((A,S)\) as in the introduction let \(P_j\)
be the span of words with at most \(j\) inputs and let \(P_0=0\).
A word is an ordered rooted tree whose internal vertices are labelled
by operations of the designated arities. Its degree is the number of
leaves. Put \(k=\dim S\). For \(1\le k\le N\) let \(\LL_{\V}(N,k)\)
be the maximum length under \(\dim A\le N\), \(\dim S=k\).
Maximizing over generating dimensions gives
\[
 \LL_{\V}(N):=\max_{1\le k\le N}\LL_{\V}(N,k),\qquad
 M_{\V}(B)=\max_{k\ge1}\LL_{\V}(k+B,k).
\]

In a positive grading \(G=\bigoplus_{j\ge1}G_j\) we require
\(\omega(G_{i_1},\ldots,G_{i_a})\subseteq G_{i_1+\cdots+i_a}\)
for every basic operation \(\omega\).

\begin{lemma}\label{lem:grade}
The associated graded algebra \(G=\bigoplus_{j\ge1}P_j/P_{j-1}\)
belongs to every identity class containing \(A\). It is generated
by \(G_1\), and its last nonzero degree is \(L(A,S)\). Every pair of
excess at most \(B\) has length at most \(r^B\).
\end{lemma}
\begin{proof}
An operation on filtered spaces of indices \(i_1,\ldots,i_a\) lands
in \(P_{i_1+\cdots+i_a}\). Lowering one index by one lowers the output
bound by one, which defines operations on the associated grading.
On homogeneous inputs every term in an identity has the same total
degree, so it suffices to project the original identity to that degree.
Multilinearity then gives the identity for arbitrary inputs. The
degree-\(j\) piece is spanned by words on \(G_1\) of degree \(j\).
Conversely, in any positive grading generated by the first piece,
the length filtration is the sum of all pieces up to its index.

Take a nonzero word of top degree on \(G_1\). All subtrees have nonzero
values. The degrees at internal vertices along a path strictly increase
towards the root. There are at most \(B\) occupied degrees above one,
so the height, counted in internal vertices, is at most \(B\).
There are at most \(r^B\) leaves.
\end{proof}

All maxima now exist, since even at unbounded \(k\) the possible lengths
at fixed excess form a finite set, nonempty by zero multiplication.
In particular \(M_{\V}(0)=1\). Adding independent zero-product directions
to both the algebra and its generating space preserves length and excess.

\begin{proposition}\label{prop:sub}
For \(a,b\ge0\),
\[
 M_{\V}(a+b)\le M_{\V}(a)M_{\V}(b),\qquad
 \sigma(\V)=\lim_{B\to\infty}\frac{F_{\V}(B)}B
            =\inf_{B\ge1}\frac{F_{\V}(B)}B.
\]
The same rate is obtained as \(\lim_{N\to\infty}N^{-1}\log_2\LL_{\V}(N)\).
\end{proposition}
\begin{proof}
Grade a maximizing pair. If the actual excess is at most \(a\), the
inequality follows from monotonicity. Otherwise retain \(G_1\) and the
first \(a\) vectors of a homogeneous basis above degree one, ordered by
nondecreasing degree. The span of the discarded vectors is an ideal,
since each operation increases the degree of any one of its homogeneous
inputs. This works also for a cut within a single degree. The greatest
retained degree \(u\) (one if \(a=0\)) is the length of the quotient,
so \(u\le M_{\V}(a)\). In \(G\), use the retained space as generators.
The remaining excess is at most \(b\). Replacing each new input by a
linear combination of words of degree at most \(u\) gives the first
inequality. For the limit formula fix \(m\ge1\) and write \(B=qm+j\)
with \(0\le j<m\), use \(F_{\V}(B)\le qF_{\V}(m)+F_{\V}(j)\), then take
the infimum over \(m\) after dividing by \(B\) and passing to the
upper limit. The total-dimension assertion is proved in
Appendix~\ref{sec:appendix} independently of the join arguments.
\end{proof}

\begin{lemma}[Truncation]\label{lem:truncate}
If a multilinear polynomial of degree \(d\) is a nonidentity of \(\V\),
it has a nonzero evaluation in a finite-dimensional positively graded member of \(\V\)
of length \(d\), generated in degree one.
\end{lemma}
\begin{proof}
Choose a nonzero evaluation on \(a_1,\ldots,a_d\) in any \(A\in\V\).
In \(\bigoplus_{i=1}^d At^i\), apply operations to coefficients and
add the exponents, taking degrees above \(d\) to be zero. Identities
hold by the common total degree on homogeneous inputs. The subalgebra
generated by the \(a_it\) is finite dimensional, since there are only
finitely many words in those generators of degree at most \(d\).
The evaluation survives in its degree-\(d\) piece.
\end{proof}

Thus \(M_{\V}\le H\) identically if and only if all tree monomials of
degrees above \(H\) vanish in \(\V\). Ordinary variables are taken
distinct when naming a monomial. They may receive repeated values
during evaluation. No polarization is used.

\section{Finite joins under a common restriction}\label{sec:join}

Write \(\Id(\V)\) for the multilinear identities of \(\V\).
An ideal is a subspace that absorbs each basic operation whenever
one of its inputs belongs to the subspace. For any
algebra \(G\), let \(I_{\V}(G)\) be the span of all their values on \(G\).
This is an ideal. Indeed, inserting an identity into one slot of a basic
operation and using fresh variables in the other slots gives another
identity. Thus \(G/I_{\V}(G)\) belongs to \(\V\). In a positive grading
this ideal is homogeneous and has no component of degree one, as one
sees by expanding each input into homogeneous components.

\begin{lemma}[Complementary substitution]\label{lem:mixed}
Let \(G\in\V_1\vee\V_2\) and \(I_i=I_{\V_i}(G)\). For \(i\ne j\)
every identity of \(\V_i\) vanishes on any tuple with an input in
\(I_j\). In particular, a basic operation with inputs in \(I_1\)
and \(I_2\) in distinct slots vanishes.
\end{lemma}
\begin{proof}
Substitute an identity of \(\V_j\) for a variable of an identity
of \(\V_i\), renaming variables to keep them distinct. The result is
an identity in both classes, hence in \(G\). Linear extension gives
the first claim. For the second, insert identities from the two classes
into the indicated slots and apply the same argument.
\end{proof}

The natural quotients by \(I_1\) and \(I_2\) can both lose the
highest degree. The next lemma recovers the part of a long word
above a chosen subtree. The subtree itself costs just one new generator
because its value already belongs to both ideals.

\begin{lemma}[Replacing a subtree]\label{lem:replace}
Let \(G\in\W\cap(\V_1\vee\V_2)\) be positively graded and generated
by \(G_1\). Let \(n=\dim G\), \(k=\dim G_1\ge1\), and let \(L\)
be the last occupied degree. Write \(I_i=I_{\V_i}(G)\) and set
\[
 J=I_1\cap I_2,\qquad Q_i=G/I_i,\qquad
 m=\max_{i=1,2} L(Q_i,(Q_i)_1).
\]
If \(L>m\), there is an integer \(m<w\le rm\) such that for each
\(i=1,2\) a member of \(\W\cap\V_i\) of dimension at most
\(n-\dim I_i+\dim J\) has length at least \(L-w+1\) on a generating
subspace of dimension \(k+1\).
\end{lemma}
\begin{proof}
All degrees above \(m\) lie in \(J\). In a nonzero word of degree
\(L\) on \(G_1\), take a subtree minimal under inclusion with degree
\(w>m\). Each child has degree at most \(m\), so \(w\le rm\).
Write \(x\) for its value and \(J_d=J\cap G_d\). Thus
\(0\ne x\in J_w\).

Fix \(i\). On the external sum
\[
 E_i=Q_i\oplus\bigoplus_{d\ge w}J_d
\]
use the operations of \(Q_i\) on the first summand. With one input
from the second summand, lift the other inputs to \(G\) and evaluate
in \(G\). The value lies in the second summand. A change of lift
introduces an input in \(I_i\) opposite one in \(J\subseteq I_{3-i}\),
so Lemma~\ref{lem:mixed} makes this well defined. Set every operation
with two or more inputs from the second summand equal to zero.

By multilinearity we check identities on tuples from the individual
summands. For a word with one leaf in the second summand, its value is the
evaluation in \(G\) on any lifts of the other leaves. This follows
along the path from that leaf to the root, using the original values
as lifts of the side branches. Two such leaves force a zero at their
first common ancestor. Consequently the identities of \(\W\) hold
by passage to \(Q_i\) or evaluation in \(G\). Those of \(\V_i\) hold
on \(Q_i\), and in the one-leaf case by Lemma~\ref{lem:mixed}.
Here the requirement that every term use every variable once is essential.

Keep the degrees of \(Q_i\) and give \(J_d\) degree \(d-w+1\).
With one shifted input, choose homogeneous lifts of the others.
Both the sum of input degrees and the output degree decrease by
\(w-1\). This gives a positive grading. Generate a subalgebra by
\((Q_i)_1\oplus Kx\). Replacing the selected subtree by \(x\) and
projecting the remaining leaves to \(Q_i\) gives a nonzero word of
degree \(L-w+1\). The grading certifies its length lower bound.
The dimension is at most \(\dim Q_i+\dim J\le n\).
\end{proof}

\Needspace{11\baselineskip}
\begin{theorem}[Relative finite join bound]\label{thm:join}
With the notation of \eqref{eq:main}, put \(h=\lceil\log_2s\rceil\)
and \(C=(r+1)^h\). Then \eqref{eq:main} holds, as do
\begin{align}
 \max_i\LL_{\D_i}(N)&\le\LL_{\U}(N)\le C\max_i\LL_{\D_i}(N),\label{eq:total}\\
 \max_i\LL_{\D_i}(N,k)&\le\LL_{\U}(N,k)
 \le C\max_{\substack{1\le i\le s\\ k\le j\le\min(N,k+h)}}
 \LL_{\D_i}(N,j).\label{eq:fixed}
\end{align}
In particular, \(\bigvee_i\D_i\subseteq\U\) and the two classes have
the same rate, namely \(\max_i\sigma(\D_i)\).
\end{theorem}
\begin{proof}
The lower bounds follow by inclusion. First take two classes and
grade a maximizing pair. Each \(Q_i\) lies in \(\D_i\), with generating
dimension \(k\) and no increase in dimension. If \(L\le m\), this
suffices. Otherwise Lemma~\ref{lem:replace} bounds \(L\) by \(rm-1\)
plus the length of a pair in either constituent, using one additional
generator and no additional dimension. Its excess is at most the
original excess minus one. Thus \(r+1\) works for all three bounds.

Arrange the \(s\) classes as the leaves of a binary tree of height
\(h\), repeating classes if necessary. Apply the two-class argument
at each split with the same \(\W\). Every step costs a factor at most
\(r+1\), increases the generating dimension by at most one and never
increases the total dimension or excess. This proves all the upper
bounds. Since the logarithms of the upper and lower bounds in
\eqref{eq:main} differ by at most \(\log_2 C\), the rate formula
follows by taking limits. The intermediate join has the same bounds.
\end{proof}

\begin{proposition}[Keeping the generating dimension]\label{prop:fixed}
At exactly \(k\) generators there is also the estimate
\[
 \LL_{\U}(k+B,k)\le
 \max_{0\le d\le B}\left\{\bigl(1+(r-1)(s-1)d\bigr)
       \max_i\LL_{\D_i}(k+B-d,k)\right\},
\]
where both factors on the right are evaluated at the same \(d\).
\end{proposition}
\begin{proof}
Grade a maximizing pair and put \(J=\bigcap_i I_{\V_i}(G)\),
\(d=\dim J\). Let \(m\) be the largest last degree of the quotients
by the individual ideals. Their dimensions are at most \(k+B-d\).
In a nonzero top word contract every maximal subtree of degree
at most \(m\) to a leaf. The remaining internal vertices have values
in \(J\). Each path has at most \(d\) of them, by distinct degrees.
Call an internal vertex bottommost if it has no internal child.
These vertices are pairwise incomparable, so the corresponding
original subtrees are disjoint. If there were at least \(s\) of them,
expand the values at \(s\) such vertices as sums of identity values,
one class per vertex. Substituting into the surrounding
tree with fresh variables gives common identities, contradicting
nonvanishing. Every internal vertex lies above or at one of these
bottom vertices. Thus there are at most \((s-1)d\) internal vertices
and at most \(1+(r-1)(s-1)d\) leaves, each accounting for at most
\(m\) original leaves.
\end{proof}

\Needspace{12\baselineskip}
\begin{example}[A strict increase at excess two]\label{ex:strict}
Take two binary operations \(\mu_1,\mu_2\). In both classes kill
all right-nested triples and all left-nested words of degree four.
For \(i=1,2\) impose in \(\V_i\) the further identities
\[
 P_{ab}=(T_i)_{ab}P_{11},\quad
 P_{ab}=\mu_b(\mu_a(x,y),z),\qquad
 T_1=\begin{pmatrix}1&0\\0&1\end{pmatrix},\quad
 T_2=\begin{pmatrix}1&1\\0&1\end{pmatrix}.
\]
Every word of degree at least four vanishes in both classes. At
excess two, a graded witness of length three would have one-dimensional
pieces in degrees two and three. On degree-one inputs the scalar
matrix of triple values would factor through the single direction
in degree two, giving rank at most one. A nonzero value would give
rank two. A single square with all further products zero realizes
length two. Hence \(M_{\V_i}(2)=2\).

For each \(i\) take basis \(e_i,u_{i,1},u_{i,2},z_i\) with only
the following possibly nonzero products given by
\[
 \mu_a(e_i,e_i)=u_{i,a},\qquad
 \mu_b(u_{i,a},e_i)=(T_i)_{ab}z_i .
\]
These tables satisfy the respective identities. In their direct
product the subalgebra generated by \(e=(e_1,e_2)\) has two independent
quadratic values \(u_a=(u_{1,a},u_{2,a})\) and two independent cubic
values \((z_1,z_2),(0,z_2)\). The span of \(u_2,(z_1,z_2)\) is an
ideal, since the second rows agree. Its graded quotient has dimension
three and length three on the image of \(e\). Common identities
survive all three operations of taking products, subalgebras and
quotients. Thus \(M_{\V_1\vee\V_2}(2)=3\) over every field.
\end{example}

\Needspace{9\baselineskip}
\section{Intersections and critical cores}\label{sec:core}

A family is \emph{downward directed} if it is nonempty and for every
two members there is a member contained in both, possibly one of the two.

\begin{lemma}[Finite-degree stabilization]\label{lem:stab}
Let \(\V=\bigcap_\lambda\V_\lambda\) for a downward directed family.
For each \(D\ge1\) there is a member whose multilinear identities
through degree \(D\) are precisely those of \(\V\).
\end{lemma}
\begin{proof}
Use the fixed names \(x_1,\ldots,x_d\) in degree \(d\). Through degree
\(D\) the formal polynomial spaces have finite total dimension. Select
a finite basis from the union of the members' identity spaces for its
linear span in each degree. Directedness gives a single member \(\V_*\)
satisfying every selected identity. Thus it satisfies every member's
identities through degree \(D\).

If an identity of \(\V\) of degree \(d\le D\) failed in \(\V_*\),
Lemma~\ref{lem:truncate} would witness this in a graded algebra of
last degree \(d\) in \(\V_*\). That algebra satisfies all the selected
identities, and all higher identities of degree above \(D\) by grading.
It therefore belongs to \(\V\), a contradiction.
\end{proof}

\begin{proposition}\label{prop:meet}
For a downward directed family as above,
\[
 M_{\V}(B)=\min_\lambda M_{\V_\lambda}(B),\qquad
 \sigma(\V)=\inf_\lambda\sigma(\V_\lambda).
\]
For each \(B\) one member realizes all minima simultaneously for
\(M(b)\) and \(\LL(k+b,k)\) with \(k\ge1\) and \(0\le b\le B\).
This member may depend on \(B\).
\end{proposition}
\begin{proof}
Apply Lemma~\ref{lem:stab} with \(D=r^B\). Every associated graded
model of the selected member at excess at most \(B\) has last degree
at most \(D\). It lies in \(\V\), proving simultaneous attainment.
For the rate, take logarithms, divide by \(B\ge1\) and commute the
infima over \(B\) and \(\lambda\) in Proposition~\ref{prop:sub}.
\end{proof}

\begin{example}[Limits of the two laws]\label{ex:limits}
For two binary products take one class in which only the first may
be nonzero and one in which only the second may be nonzero.
Repeated squaring gives rate one in each, but their intersection
has rate zero.

For any \(\V\), let \(\V^{[H]}\) impose in addition that all monomials
of degree above \(H\) vanish. These classes increase to a join equal
to \(\V\), since every nonidentity of \(\V\) survives in one of
them by truncation. For \(H\ge r^B\) their maxima already agree with
\(M_{\V}(B)\) by grading. Yet every \(\V^{[H]}\) has rate zero.
Taking the unrestricted binary class gives a countable join of
rate one.
\end{example}

Call \(\C\) \emph{rate-critical} if \(\sigma(\C)>0\) and every
proper subclass has smaller rate. Call it \emph{minimal unbounded}
if \(M_{\C}\) is unbounded and every proper subclass has bounded
length. Primeness below refers to joins with finitely many constituents.

\begin{theorem}[Critical cores]\label{thm:core}
Every \(\V\) of positive rate contains a rate-critical class of
the same rate. Every \(\V\) of unbounded length contains a minimal
unbounded class. In either case the critical class \(\C\) satisfies
\[
 \C\subseteq\bigvee_{i=1}^s\V_i
 \quad\Longrightarrow\quad
 \C\subseteq\V_i\ \text{for some }i.
\]
For any fixed set \(E\) of nonnegative integers, there also exists
a minimal subclass of \(\V\) agreeing with \(M_{\V}\) on \(E\).
\end{theorem}
\begin{proof}
Subclasses form a set, since each is determined by its multilinear
theory. Order the subclasses with the required property by reverse
inclusion. The original class belongs to this set. For the rate
and the specified values on \(E\), Proposition~\ref{prop:meet}
shows that the intersection of a nonempty chain still has the property.

For the unbounded case fix \(D\ge2\). Length at least \(D\)
somewhere is equivalent to a monomial nonidentity in the window
\begin{equation}\label{eq:window}
                  D\le d\le D+r-2.
\end{equation}
Indeed, start with a nonzero top word of degree at least \(D\)
in a graded witness. Replace an internal vertex having only leaf
children, together with those children, by a fresh variable assigned
the value of that product. This preserves the nonzero evaluation
and decreases the degree by between one and \(r-1\). Continue until
the degree would fall below \(D\). The last word of degree at least
\(D\) has degree at most \(D+r-2\). Its inputs need not lie in the
first graded piece. It is a nonidentity, which is all that is needed.
Conversely, Lemma~\ref{lem:truncate} converts such a nonidentity to
a length witness. In particular the binary test uses degree \(D\)
alone. If the intersection of a chain of unbounded classes had
length bounded by \(D-1\), Lemma~\ref{lem:stab} through \(D+r-2\)
would make one member vanish throughout \eqref{eq:window}, which is
impossible. Zorn's lemma now gives all three minimality assertions.

If \(\C\) is contained in the indicated join, take \(\W=\C\) in
Theorem~\ref{thm:join}. In the rate case one of the intersections
\(\C\cap\V_i\) has its full rate. In the unbounded case at least
one is unbounded by \eqref{eq:main}. Minimality gives equality with
\(\C\) in either case.
\end{proof}

The width of \eqref{eq:window} is optimal for general signatures.
For a single \(r\)-ary operation with \(r\ge3\), every word has degree
\(1\bmod (r-1)\). In the unrestricted class and for \(D=2+j(r-1)\),
\(j\ge0\), the first possible degree at least \(D\) is \(D+r-2\),
attained by repeated expansion of one leaf. Thus no smaller uniform
upper endpoint works.

A minimal unbounded class of positive rate is automatically
rate-critical, since every bounded class has rate zero. The unbounded
core guaranteed by the theorem need not have the rate of its parent.

\begin{example}
For one associative commutative product the ideal generated by \(x\)
in \(K[x]/(x^{B+2})\), generated as an algebra by \(x\), realizes
\(M(B)=B+1\). Every further multilinear identity that is not already
valid reduces to a nonzero scalar multiple of a single product.
It therefore bounds length. This gives a minimal unbounded class of
rate zero over any field. Compare \cite[Remark~1]{MV}.
\end{example}

In particular, the unrestricted binary class has rate one and
contains this minimal unbounded class of rate zero.

The choice of \(E\) in Theorem~\ref{thm:core} precedes the search
for a minimal class. If the starting point of a tail can vary with
the subclass, the resulting assertion fails, as we now show.

\Needspace{14\baselineskip}
\section{Removing bounded classes and counting trees}\label{sec:trees}

\begin{theorem}[Exact removal]\label{thm:remove}
Suppose \(M_{\A}\le H\) everywhere and \(\U\subseteq\A\vee\D\).
Every pair in \(\U\) of length \(L>H\) can be replaced by one in
\(\U\cap\D\) of length \(L\), with the same generating dimension
and no larger total dimension. In particular each of
\(M_{\U}(B),\LL_{\U}(N),\LL_{\U}(N,k)\) agrees with the corresponding
maximum in \(\U\cap\D\) whenever its own value exceeds \(H\).
\end{theorem}
\begin{proof}
In the associated graded model \(G\) we claim
\[
 I_{\D}(G)\subseteq\bigoplus_{2\le j\le H}G_j.
\]
To test a homogeneous value of degree \(j\), expand the inputs of
an identity of \(\D\) into words on \(G_1\). For each choice of words
give their leaves disjoint fresh names, using the same named word
for a given variable in every term. The resulting degree-\(j\)
polynomial is an identity of \(\D\). If \(j>H\), every monomial
in it vanishes in \(\A\) by Lemma~\ref{lem:truncate}. The polynomial
is then a common identity, and its evaluation in \(G\) is zero.
The claim follows by linearity. Quotienting by \(I_{\D}(G)\) retains
both the first piece and all pieces above \(H\), in particular the
last one. The quotient remains in \(\U\) and belongs to \(\D\).
The opposite inequalities for maxima follow by inclusion.
\end{proof}

The least dimension of a generating subspace attaining
\(M_{\U}(B)>H\) is also preserved. Each maximum that is unbounded
eventually exceeds \(H\), by monotonicity. For a prescribed \(k\)
one must test the threshold for \(\LL_{\U}(N,k)\) itself.

\paragraph{Why the fixed-\(k\) qualification matters.}
Over a field of characteristic different from two, take one product.
Let \(\A\) kill all words of degree three, let \(\D\) impose
\(xy+yx=0\), and put \(\U=\A\vee\D\). Here \(H=2\).
The class \(\D\) has unbounded length. On a basis \(e,v_1,\ldots,v_m\)
use just \(ev_i=-v_ie=v_{i+1}\) for \(1\le i<m\). The generators
\(e,v_1\) have length \(m\), by grading \(e\) in degree one and
\(v_i\) in degree \(i\). Yet for every \(N\ge2\),
\[
     \LL_{\U}(N,1)=2,\qquad \LL_{\U\cap\D}(N,1)=1.
\]
In \(\D\) every square vanishes. The upper bound of two in \(\U\)
follows from Theorem~\ref{thm:remove}, since any longer witness
would survive in \(\D\) on one generator. The algebra with basis
\(x,y\) and only \(x^2=y\) belongs to \(\A\) and attains two.

\subsection{Classes defined by forbidden trees}
In the constructions below all products are binary. A shape is a planar
binary tree with labelled internal vertices and unlabelled leaves.
Call a set \(\Tt\) of shapes admissible if it contains a leaf and is
closed under taking rooted subtrees and replacing any subtree by a leaf
(pruning). These two operations describe the factor relation on
syntax trees studied by Giraudo~\cite[Section~2.1]{Giraudo}.
Write \(\V(\Tt)\) for the class defined by setting every
monomial of shape outside \(\Tt\) equal to zero. The next argument
is the monomial basis construction for these trees, with distinct
colours tracking permutations of the variables. Compare the general
operadic basis criterion in \cite[Proposition~2.5]{Qi}.

\begin{lemma}\label{lem:trees}
The multilinear identities of \(\V(\Tt)\) are spanned by the forbidden
monomials. Nonempty joins and intersections of these classes correspond
to unions and intersections of their sets of shapes.
\end{lemma}
\begin{proof}
Fix \(d\) and use as basis all allowed shapes of at most \(d\) leaves
whose leaves are coloured from \(\{1,\ldots,d\}\). Multiply by grafting
at a root with the specified label, returning zero if the result is
absent. A surviving evaluation implies that the original shape is allowed,
by pruning the trees substituted at its leaves. The algebra thus belongs
to \(\V(\Tt)\). On the \(d\) distinct single-leaf colours, all allowed
degree-\(d\) multilinear monomials give distinct basis vectors. This
proves the span assertion and the claim about common identities.
Intersections simply impose all the forbidden monomials together.
\end{proof}

We will also use a smaller algebra for a single allowed shape \(T\).
Take one basis vector for each distinct rooted subtree of \(T\),
with no colours, and apply the same grafting rule. A nonzero evaluation
on basis inputs gives a rooted subtree of \(T\). Pruning the trees
at the inputs recovers the evaluated shape, so every forbidden
monomial vanishes in this smaller algebra as well. All basis vectors
are generated from the leaf. Grading by leaf count gives length equal
to the number of leaves of \(T\). In a tree built by the same rule at
each vertex of a given depth, with identical continuing subtrees and
a fixed side for a sole continuation, there is one subtree type per
height. A height-\(h\) tree of this form costs exactly \(h\) in excess.

\subsection{A sequence of bounded classes}
Consider products labelled \(0\) and \(*\). Periodic words have been
used to study codimension growth of almost nilpotent varieties
\cite{MVwords}. Here labels control how often a tree may branch.
Fix integers \(H_n\ge1\) tending to infinity. For \(n\ge1\), let
\(\Tt_n\) consist of shapes of height at most \(H_n\) subject to two rules.
\begin{enumerate}[label=(\roman*)]
\item A vertex labelled \(0\) has at most one internal child.
\item The sequence of internal labels on each root-to-leaf path is
a consecutive block of the doubly infinite periodic word
\(( *0^{n-1})^{\mathbb Z}\).
\end{enumerate}
Both rules survive taking subtrees and pruning. Define
\[
 \A_n=\V(\Tt_n),\quad \V=\bigvee_{n\ge1}\A_n,\quad
 \V_m=\bigvee_{n>m}\A_n,\quad \R=\bigcap_{m\ge1}\V_m.
\]
Each \(\A_n\) has length at most \(2^{H_n}\). The intersection \(\R\)
will measure what survives removal of every finite initial segment.

\begin{proposition}\label{prop:count}
Put \(S_n(h)=1+\sum_{j=0}^{h-1}2^{\lceil j/n\rceil}\), including
\(S_n(0)=1\). For \(k\ge1\),
\begin{equation}\label{eq:count}
 \LL_{\V}(k+B,k)=M_{\V}(B)=\max_{n\ge1} S_n(\min(B,H_n)).
\end{equation}
Moreover \(M_{\R}(B)=2B\) for \(B\ge1\). Every subclass
\(\U\subseteq\V\) with \(M_{\U}\) not \(O(B+1)\) has a proper
subclass with the same \(M\) and the same \(\LL(N)\) eventually.
\end{proposition}
\begin{proof}
A nonzero word of top degree on \(G_1\) in a graded witness has height at most \(B\) and belongs
to some \(\Tt_n\) by Lemma~\ref{lem:trees}. At depth \(j\) there are
at most \(2^{\lceil j/n\rceil}\) internal vertices. Indeed, keep only
paths to these vertices. In the first \(j\) levels any such path
has at most \(\lceil j/n\rceil\) possible branching points.
Contracting vertices with a single continuation gives the bound.
A binary tree has one more leaf than internal vertices, giving the
upper bound in \eqref{eq:count}.

The case \(B=0\) uses a single leaf. For positive height, start the period at a star and use its successive
symbols uniformly by depth. Before the last internal level, continue
on both sides of a star and only on the left at a zero. Give each
last internal vertex two leaves. Every level bound is attained.
The single-tree algebra above has one generator and excess equal
to the chosen height. Padding gives the same maximum for every \(k\).
Figure~\ref{fig:tree} illustrates the count.

\begin{figure}[H]
\centering
\begin{minipage}[c]{.57\linewidth}
\centering
\setlength{\unitlength}{1pt}
\begin{picture}(208,107)(4,-4)
\put(108,96){\makebox(0,0){\(\ast\)}}
\put(100,92){\line(-2,-1){32}}
\put(116,92){\line(2,-1){32}}
\multiput(60,72)(96,0){2}{\makebox(0,0){\(0\)}}
\multiput(57,66)(96,0){2}{\line(-1,-2){6}}
\multiput(63,66)(96,0){2}{\line(1,-2){9}}
\multiput(72,48)(96,0){2}{\circle*{3.8}}
\multiput(48,48)(96,0){2}{\makebox(0,0){\(\ast\)}}
\multiput(44,44)(96,0){2}{\line(-1,-1){15}}
\multiput(52,44)(96,0){2}{\line(1,-1){15}}
\multiput(24,24)(48,0){4}{\makebox(0,0){\(0\)}}
\multiput(21,18)(48,0){4}{\line(-1,-2){9}}
\multiput(27,18)(48,0){4}{\line(1,-2){9}}
\multiput(12,0)(24,0){8}{\circle*{3.8}}
\end{picture}
\end{minipage}%
\begin{minipage}[c]{.42\linewidth}
\centering
\small
\begin{tabular}{@{}ccc@{}}
\toprule
Depth & Label & Internal vertices\\
\midrule
0 & \(\ast\) & 1\\
1 & \(0\)    & 2\\
2 & \(\ast\) & 2\\
3 & \(0\)    & 4\\
\bottomrule
\end{tabular}
\end{minipage}
\caption{The period \(\ast 0\) at height four. The nine internal vertices
give ten leaves (dots). Only five distinct rooted subtrees occur,
including the leaf, so their algebra has excess four.}\label{fig:tree}
\end{figure}

The shapes of \(\R\) are exactly those obeying rule (i) with at most
one star on any path. Two successive stars on a path would determine
\(n\) by their distance. Conversely any finite path with at most one
star is allowed for all sufficiently large periods, and the height
bounds tend to infinity. There is at most one internal vertex at
depth zero and at most two at each later depth. A star at the root
above two equal chains of zeros attains the bound \(2B\).

Finally \(\U\) cannot be contained in \(\R\), so for some \(m\)
the class \(\U\cap\V_m\) is proper in \(\U\). The finite join of
\(\A_1,\ldots,\A_m\) is bounded, since monomials above the largest
of their length bounds vanish in all of them. Apply
Theorem~\ref{thm:remove} to that join and \(\V_m\). Both maxima
are unbounded for \(\U\), since each finite witness has finite
total dimension. This proves eventual equality.
\end{proof}

The last argument makes no monomial assumption on the identities
defining \(\U\). In fact \(\V\) and \(\R\) have exactly the same
minimal unbounded subclasses. By Theorem~\ref{thm:core}, each such
subclass of \(\V\) must lie in every tail, since the complementary
finite join is bounded. The converse follows by inclusion.

\section{When finer growth has no minimal representative}\label{sec:scales}

Write \(f\asymp g\) if their ratio stays between positive constants
eventually, and \(f\sim g\) if it tends to one. A positive sequence
\(g\) on the positive integers is regularly varying with finite
index \(p\) if \(g(\lfloor tB\rfloor)/g(B)\to t^p\) for each \(t>0\).

\begin{theorem}\label{thm:regular}
Let \(g\) be nondecreasing and regularly varying with finite
index \(p\ge1\), with \(g(B)/B\to\infty\). Over any field there
is a class \(\V\) defined by monomial identities in two binary
products such that
\[
 M_{\V}(B)=\LL_{\V}(B+1,1)=\LL_{\V}(B+1)\sim g(B).
\]
For every identity subclass \(\U\subseteq\V\) with \(M_{\U}\asymp g\)
there are a proper subclass \(\U'\subsetneq\U\) and thresholds
\(B_0,N_0\) such that
\[
 M_{\U'}(B)=M_{\U}(B)\quad(B\ge B_0),\qquad
 \LL_{\U'}(N)=\LL_{\U}(N)\quad(N\ge N_0).
\]
In particular, neither agreement up to constant factors, asymptotic
equivalence, nor eventual equality with \(M_{\V}\) admits a minimal
representative inside \(\V\).
\end{theorem}
\begin{proof}
Let \(G(b)=\max\{g(b),2b\}\) and in Proposition~\ref{prop:count} choose
\begin{equation}\label{eq:cut}
 H_n=\min\{h\ge1:S_n(h)>G(h)\}-1 .
\end{equation}
Regular variation and monotonicity give \(G(2b)\le C_0 G(b)\) for
some constant \(C_0>1\). By iterating this inequality we have
\[
 G(h)\le C_0(h/n)^{\log_2 C_0}G(n)\qquad(h\ge n).
\]
Thus the crossing exists because \(S_n\) grows exponentially at
fixed \(n\). Also \(S_n(h)=2h\) for \(1\le h\le n\), and \(S_n(h)\)
decreases weakly with \(n\). Hence \(H_n\ge n\) and the heights
are nondecreasing. By construction and monotonicity of \(G\),
every term of the maximum in \eqref{eq:count} is at most \(G(B)\)
for \(B\ge1\).

We verify that consecutive heights have asymptotic ratio one.
For \(h\ge1\), division of \(h-1\) by \(n\) gives the exact count
\[
 S_n(h)=(n+t)2^{q+1}-2(n-1),\qquad
 h-1=qn+t,\quad 0\le t<n.
\]
Indeed, the \(q\) full blocks after \(j=0\) contribute
\(n(2+4+\cdots+2^q)\) (zero for \(q=0\)), and each of the last \(t\) summands is \(2^{q+1}\). For \(h\ge n\), the last \(n\) summands are at least
\(2^{h/n-1}\) each and the next one is at most \(2^{h/n+1}\).
Together with the exact count this gives
\begin{equation}\label{eq:sum}
 \tfrac12 n2^{h/n}\le S_n(h)\le 4n2^{h/n},\qquad
 \frac{S_n(h+1)}{S_n(h)}\le1+\frac4n .
\end{equation}
Put \(u_n=\log_2(G(n)/n)\), which tends to infinity. Fix \(0<\epsilon<1\).
For \(n\le h\le(1-\epsilon)nu_n\), the upper bound in \eqref{eq:sum}
is at most \(4G(n)2^{-\epsilon u_n}<G(h)\) for large \(n\).
At \(h=\lceil(1+\epsilon)nu_n\rceil\) the lower bound is at least
\(G(n)2^{\epsilon u_n}/2\), exceeding \(G(h)\) by the polynomial
comparison above. This proves \(H_n\sim nu_n\). Monotonicity and
doubling give \(u_{n+1}-u_n=O(1)\), so \(H_{n+1}/H_n\to1\).

At the crossing,
\[
 S_n(H_n)\le G(H_n)\le G(H_n+1)<S_n(H_n+1)
 \le(1+4/n)S_n(H_n).
\]
For each large \(B\) take the largest \(n\) with \(H_n\le B\).
Then \(H_n/B\to1\). For every fixed \(0<t<1\), eventually
\(G(\lfloor tB\rfloor)\le G(H_n)\le G(B)\). Regular variation
followed by \(t\uparrow1\) gives \(G(H_n)\sim G(B)\). Hence this
one term of \eqref{eq:count} is asymptotic to \(g(B)\). One generator
attains the maximum, which proves the total dimension formula since
\(\LL_{\V}(B+1)\le M_{\V}(B)\). The proper reduction follows from
Proposition~\ref{prop:count}.
\end{proof}

For \(g(B)=B^2\), the first heights \(H_1,\ldots,H_5\) are
\(4,10,18,26,36\). At \(B=10\), for instance, the second period
gives \(S_2(10)=3\cdot2^5-2=94\) leaves. The first period has stopped at \(16\) leaves
and later periods branch no faster than the second.

\Needspace{10\baselineskip}
\begin{proposition}[Separation at positive rate]\label{prop:positive}
There is a three-product monomial class \(\V\) with
\[
 \log_2 M_{\V}(B)=B/2+\sqrt B+O(1).
\]
Every subclass \(\U\) with \(M_{\U}\asymp M_{\V}\) admits a proper reduction
preserving \(M\) eventually. Rate-critical subclasses of rate \(1/2\)
exist in \(\V\), and every such \(\C\) has
\(\log_2 M_{\C}(B)=B/2+O(1)\).
\end{proposition}
\begin{proof}
For each \(n\ge1\) let \(\mathcal B_n\) be the class defined by
the path rules of Section~\ref{sec:trees} with three labels \(0,1,*\),
height bound \(4n^2\), and period \((*1(01)^{n-1})^{\mathbb Z}\).
Both \(1\) and \(*\) may branch. Only \(0\) is restricted to at most
one internal child. Set
\[
 \V=\bigvee_{n\ge1}\mathcal B_n,\qquad
 \mathcal D_m=\bigvee_{n>m}\mathcal B_n,\qquad
 \mathcal R_*=\bigcap_{m\ge1}\mathcal D_m .
\]
For a block of length \(j\), let \(b\) count its ones and stars.
Ones occur every other position and stars once per \(2n\) positions.
Hence \(|b-\beta_n j|\le2\) for \(\beta_n=1/2+1/(2n)\), uniformly
in the starting position and \(n\).

Put \(h=\min(B,4n^2)\) for \(B\ge1\). The argument of
Proposition~\ref{prop:count} bounds the internal vertex count at
depth \(j\) by \(2^{\beta_n j+2}\). A uniform tree attains at least
\(2^{\beta_n(h-1)-2}\) internal vertices on its last level, at excess
\(h\). Summing the upper bounds costs a constant independent of \(n\)
because \(2^{\beta_n}\ge\sqrt2\). Every surviving top word belongs
to some constituent by Lemma~\ref{lem:trees}, so
\[
 \log_2 M_{\V}(B)=\max_{n\ge1}\{\beta_n\min(B,4n^2)\}+O(1).
\]
For \(2n\le\sqrt B\) the expression is \(2n^2+2n\le B/2+\sqrt B\).
For \(2n\ge\sqrt B\) it is \(B/2+B/(2n)\le B/2+\sqrt B\).
Choosing \(n=\lceil\sqrt B/2\rceil\) incurs a loss
\(\sqrt B(2n-\sqrt B)/(2n)<2\).

In \(\mathcal R_*\) two successive stars on a path would determine
the period by their distance and so exclude the path from some tail.
Thus along the first \(j\) levels there are at most
\(\lceil j/2\rceil+1\) branching positions. The level bound gives
\(M_{\mathcal R_*}(B)=O(2^{B/2})\).
A subclass \(\U\) with \(M_{\U}\asymp M_{\V}\) cannot lie in
\(\mathcal R_*\). For some \(m\), the intersection \(\U\cap\mathcal D_m\)
is proper and preserves the eventual maxima by Theorem~\ref{thm:remove},
since the first \(m\) constituents form a bounded join.

For a rate-critical subclass \(\C\) of rate \(1/2\), the same theorem
makes \(\C\cap\mathcal D_m\) have the full rate for every \(m\).
Criticality gives \(\C\subseteq\mathcal R_*\), proving the upper
bound for \(\C\). The infimum formula in Proposition~\ref{prop:sub}
gives \(M_{\C}(B)\ge2^{B/2}\). Existence follows from
Theorem~\ref{thm:core}.
\end{proof}

Both constructions permit infinite lists of monomial identities.
In each example the finite initial segments can be removed without
altering eventual maxima, but their successive removal leaves an
intersection of strictly smaller growth order. The constructions make
no assertion of finite presentability by identities.

\appendix
\section{Why the two dimension bounds give the same rate}\label{sec:appendix}

The issue is that the excess bound leaves the generating dimension
unrestricted. We show that a sublinear number of generators suffices
to witness the same maximum. The restriction of a generating space
for a bilinear map has a precedent in the enumeration of finite rings
\cite[Corollary~5.3]{KP}. In the finite-field setting, for a spanning bilinear map
\(b:V\times V\to W\) one may apply that result to the algebra
\(V\oplus W\) with product \(b\) and annihilator containing \(W\),
then project the resulting subalgebra to \(V\). For a single
symmetric bilinear map over any field, Poonen~\cite[Corollary~10.3]{Poonen}
gives the bound \(\dim W+1\). We need a common subspace for several
targets and maps of different arities.

\begin{lemma}\label{lem:compression}
Let \(V\) be finite dimensional and \(n,t,D\ge1\) integers.
Suppose there are at most \(n\) target spaces \(W\), each of
dimension at most \(t\). For each \(W\) a finite
family of multilinear maps \(V^a\to W\), \(0\le a\le D\), has values
spanning \(W\), with arity zero denoting a fixed vector. There is a common \(U\subseteq V\) with
\[
 \dim U\le t+D-1+\lceil\log_2 n\rceil
\]
such that all the spanning properties hold on restriction to \(U\).
\end{lemma}
\begin{proof}
Over \(\Fq\), a nonzero scalar \(a\)-linear form vanishes identically
on at most \((q^a-1)/(q-1)\) hyperplanes. In fact choose a maximal
independent family of normals of such hyperplanes, extend it to a
dual-space basis, and take the corresponding primal basis. Any basis
tuple with nonzero value must contain the basis vector paired with
each chosen normal. There can be at most \(a\) of them. Counting
lines in their span gives the bound, also valid for constants.

For every nonzero functional on each \(W\), choose a map giving a
nonzero scalar form after composition. Any hyperplane losing a spanning
property kills at least one of these forms. If \(m=\dim V\ge t+D+\lceil\log_2 n\rceil\),
then \(q^m\ge nq^{t+D}\). The number excluded is at most
\[
 n(q^t-1)(q^D-1)/(q-1)<(q^m-1)/(q-1).
\]
Restrict to a remaining hyperplane and repeat.

Over an infinite field start with \(U=0\). For each \(W\), let
\(E_i\) be the span of values allowing at most \(i\) inputs outside \(U\),
and write \(m_i=\dim W-\dim E_i\). Thus
\(t\ge m_0\ge\cdots\ge m_D=0\). Whenever \(m_i>m_{i+1}\), take an
evaluation in \(E_{i+1}\setminus E_i\) and leave one unrestricted
input open. Modulo \(E_i\) this defines a nonzero linear map.
Choose \(v\) outside the finitely many resulting kernels for all
targets and indices, possible since the field is infinite.
Adjoin \(v\) to \(U\). Writing \(m_i^{(\ell)}\) for the deficit after
\(\ell\) steps, a strict gap gives a drop by at least one, and no
deficit can increase. For \(i<D\) we therefore have
\[
 m_i^{(\ell+1)}\le
 \max\{m_i^{(\ell)}-1,m_{i+1}^{(\ell)}\},\qquad m_D^{(\ell)}=0.
\]
Induction gives \(m_i^{(\ell)}\le\max(0,t+D-1-i-\ell)\) for \(i<D\).
All targets are spanned after at most \(t+D-1\) steps.
\end{proof}

\begin{proof}[Proof of the last assertion of Proposition~\ref{prop:sub}]
Take a graded maximizer \(G\) for \(M_{\V}(B)\). For large \(B\) put
\[
 h=\lfloor\tfrac12\log_r B\rfloor,\qquad
 t=\lfloor B/h\rfloor,\qquad D=r^h .
\]
Among occupied components above degree one call \(G_j\) large if
\(\dim G_j>t\). There are at most \(h-1\) large components.

For each \(j>1\) with \(G_j\ne0\), span \(G_j\) by products of lower
homogeneous pieces. Whenever an input is a large component, expand
it recursively in the same manner. Stop at degree one or a small
component. Supply basis vectors at the small components in all
possible ways, keeping degree-one slots free. Below the root each
path uses at most \(h-1\) expansions, as the large degrees strictly
decrease. The resulting multilinear maps on \(G_1\) thus have
arity at most \(D\), and their values span \(G_j\).

For large targets only, apply a nonzero functional after the last
operation, reducing the target to the field. There are at most \(B\)
targets. Lemma~\ref{lem:compression} gives a common subspace \(U\)
of dimension at most \(t+D-1+\lceil\log_2 B\rceil=o(B)\). The subalgebra
it generates contains every small component above degree one and
meets every large one nontrivially. Indeed, in increasing degree order,
the fixed basis inputs in the preceding expressions have already
been generated. At a small root the values still span, and at a large
root at least one value survives the functional. This suffices
because no expansion for a higher target ever stops at a large
component. Thus no basis of a large component needs to be recovered.

Consequently the last degree survives at total dimension at most
\(B+o(B)\). If \(G=G_1\), one line suffices. For \(0<\epsilon<1\)
take \(B=\lfloor(1-\epsilon)N\rfloor\). For large \(N\),
\[
 M_{\V}(B)\le\LL_{\V}(N)\le M_{\V}(N-1).
\]
Take base-two logarithms, divide by \(N\), and let \(N\to\infty\)
and then \(\epsilon\downarrow0\).
\end{proof}

\Needspace{14\baselineskip}
\pdfbookmark[1]{Funding and AI use declaration}{declarations}
\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.

\medskip
\pdfbookmark[1]{References}{bibliography}


\small
\begin{thebibliography}{99}

\bibitem{GLZ}
A. Giambruno, D. La Mattina and M. Zaicev,
\emph{Classifying the minimal varieties of polynomial growth},
Canad. J. Math. \textbf{66} (2014), 625--640.
\doi{10.4153/CJM-2013-016-5}.

\bibitem{GZ}
A. Giambruno and M. Zaicev,
\emph{Minimal varieties of algebras of exponential growth},
Adv. Math. \textbf{174} (2003), 310--323.
\doi{10.1016/S0001-8708(02)00047-6}.

\bibitem{Giraudo}
S. Giraudo,
\emph{Tree series and pattern avoidance in syntax trees},
J. Combin. Theory Ser. A \textbf{176} (2020), 105285.
\doi{10.1016/j.jcta.2020.105285}.

\bibitem{GK20}
A. E. Guterman and D. K. Kudryavtsev,
\emph{Upper bounds for the length of non-associative algebras},
J. Algebra \textbf{544} (2020), 483--497.
\doi{10.1016/j.jalgebra.2019.10.030}.

\bibitem{GK22}
A. Guterman and D. Kudryavtsev,
\emph{Algebras of slowly growing length},
Internat. J. Algebra Comput. \textbf{32} (2022), 1307--1325.
\doi{10.1142/S0218196722500564}.

\bibitem{GKM}
A. E. Guterman, D. K. Kudryavtsev and O. V. Markova,
\emph{The length of a direct sum of nonassociative algebras},
J. Math. Sci. \textbf{249} (2020), 158--166.
\doi{10.1007/s10958-020-04929-4}.

\bibitem{KP}
R. L. Kruse and D. T. Price,
\emph{Enumerating finite rings},
J. London Math. Soc. (2) \textbf{2} (1970), 149--159.
\doi{10.1112/jlms/s2-2.1.149}.

\bibitem{LiQi}
Y. Li, Z. Qi, Y. Xu, J. J. Zhang, Z. Zhang and X. Zhao,
\emph{Symmetric operads of GK-dimension one},
preprint (2026), \href{https://arxiv.org/abs/2604.11469}{arXiv:2604.11469}.

\bibitem{MV}
S. Mishchenko and A. Valenti,
\emph{An almost nilpotent variety of exponent 2},
Israel J. Math. \textbf{199} (2014), 241--257.
\doi{10.1007/s11856-013-0029-4}.

\bibitem{MVwords}
S. Mishchenko and A. Valenti,
\emph{An uncountable family of almost nilpotent varieties of polynomial growth},
J. Pure Appl. Algebra \textbf{222} (2018), 1758--1764.
\doi{10.1016/j.jpaa.2017.08.004}.

\bibitem{Poonen}
B. Poonen,
\emph{The moduli space of commutative algebras of finite rank},
J. Eur. Math. Soc. \textbf{10} (2008), 817--836.
\doi{10.4171/JEMS/131}.

\bibitem{Qi}
Z. Qi, Y. Xu, J. J. Zhang and X. Zhao,
\emph{Growth of nonsymmetric operads},
Indiana Univ. Math. J. \textbf{72} (2023), 651--697.
\doi{10.1512/iumj.2023.72.9243}.

\bibitem{Schafer}
R. D. Schafer,
\emph{An Introduction to Nonassociative Algebras},
Academic Press, New York, 1966.

\end{thebibliography}
\end{document}